\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{The depth cost of optimal pebbling on superconcentrators}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\usepackage{needspace}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Can a shallow network be traversed as fast as a deep one
with the same memory? An $N$-superconcentrator connects any
two equally sized sets of inputs and outputs by vertex-disjoint
paths, with the pairing left free. For depth $O(d)$ and space
$b$, the optimal time to pebble all outputs is of order
$(N^2/b)(1+\sqrt{\log(N/b)/\log(2d)})$
when $d\ge\log_2(2N)$ and $C\log(2N)\le b\le N$.
The lower bound allows white pebbles and graphs of any size.
For each depth parameter, one linear-size graph with binary
degrees attains the bound at every such budget using only black
pebbles. For integer $d$ a randomized polynomial-time construction succeeds
with high probability.

Short paths crossing a long stretch of a schedule force many
pebbles to stay put. To match this constraint we split rows of
gates into banks. Sweeping one bank at a time frees enough space
to keep the merges shallow.

The lower bound also holds for fixed-address Boolean programs
with two-input gates and a charge for each output bit.
On independent uniform $N$-bit inputs to a fixed nonlinear integer
polynomial, it suffices to predict a $1/2+\epsilon$ fraction of the
low $N$ bits correctly with probability at least $2^{-b}$, for fixed
$\epsilon>0$. Matching this bound for a prescribed polynomial remains open.

\end{abstract}

\section{One network for all budgets}

How much time does depth buy when we have just $b=C\log(2N)$
pebbles for a sufficiently large constant $C$?
\[
\begin{array}{l|c}
\text{Depth budget} & \text{Optimal time divided by }N^2/b\\ \hline
 O(\log N) & \Theta\bigl(\sqrt{\log N/\log\log N}\bigr)\\[3pt]
 O\bigl(\exp(\sqrt{\log N})\bigr) & \Theta\bigl((\log N)^{1/4}\bigr)\\[3pt]
 O(N^\alpha),\quad 0<\alpha\le 1\ \text{fixed} & \Theta(1)
\end{array}
\]
Even the middle budget exceeds every fixed power of $\log N$,
yet the time penalty still grows with $N$.

An \(N\)-superconcentrator is an acyclic graph with \(N\) sources and \(N\) sinks. For all equally sized subsets of sources and sinks there are vertex-disjoint directed paths joining the two sets. Linear size counts vertices and edges. Binary degrees mean maximum indegree and outdegree at most two. Depth counts edges on a longest directed path.

A black move places one pebble with all parents present or removes one pebble. Start and end empty and visit every sink. There is no requirement to keep all sinks at once. Count moves including removals. Write \(R=N/b\) for \(b\) places. At space \(C\log(2N)\le b\le N\) our results are as follows.

\begin{itemize}
\tightlist
\item
  At depth \(O(d)\), \(d\ge\log_2(2N)\), time \(\Theta(NR(1+\sqrt{\log R/\log(2d)}))\) is necessary and attainable. We give the lower bound first and the matching construction before the applications. One linear-size binary-degree graph works throughout the range of \(b\).
\item
  With a deterministic polynomial-time construction we obtain a linear-size binary-degree graph of depth \(O(\log(2N))\) and black time \(O(NR\log^a(2R))\) for some absolute \(a\). Explicitness concerns producing the whole graph. We make no claim on local query times.
\end{itemize}

\textbf{The boundary for constant overhead.}
In the stated range the extra factor stays bounded exactly when
\(\log(N/b)=O(\log(2d))\), or equivalently
\(N/b\le (2d)^C\) for some fixed \(C\). Thus at logarithmic depth
we can afford to divide the memory by any fixed power of \(\log N\)
and still attain order \(N^2/b\). A larger than polylogarithmic
ratio \(N/b\) rules out a uniform constant. At the other extreme,
taking \(d=N\) attains this order throughout the space range.

\textbf{Comparison.}
For linear-size graphs, the survey of Nordstr\"om
\cite[Theorems 5.5 and 5.6, Open Problem 3]{peb} reports
upper bounds of the form \(O(NR^\alpha)\) with
\(\alpha=156.67\) for explicit linear graphs and \(\alpha=9.84\)
for existence, against a lower exponent of one. Taking \(d=N\)
closes this exponent gap for existence. Our deterministic construction
still pays a polylogarithmic factor in \(2R\). Pippenger's
abstract~\cite{pippenger} reports a pebbling tradeoff.
We limit our comparison with it to the abstract and make no
priority claim for unrestricted depth or size.

The first construction uses expanders~\cite{teu,hlw}. Why does
it still lose logarithms? We adapt a rectangle count~\cite{dr}
to show what goes wrong when the same table of intermediate
values must serve every output. Changing the table over time
gives the next construction. Splitting it into banks then lets
us control depth. The final section applies the lower bound to
programs and identifies where a matching example is possible.

\Needspace{18\baselineskip}
\section{Why a fast schedule needs depth}\label{sec:1}

\begin{statementblock}{Theorem}{main}{The price of depth}

For every \(N\)-superconcentrator of depth \(d\ge1\), every complete black-white pebbling in space \(b\le N\) takes at least

\[ \Omega\left(\frac{N^2}{b}
   \left(1+\sqrt{\frac{\log(N/b)}{\log(2d)}}\right)\right)\]

moves. No size or degree bound is needed. In particular, at \(b=\Theta(\log N)\) a constant factor over \(N^2/b\) forces polynomial depth. In fact for \(N\ge16b\) it suffices that every choice of \(4b\) sources and \(4b\) sinks admits \(4b\) disjoint paths of length at most \(d\). Other paths may be arbitrarily long.

\end{statementblock}

\textbf{Read the schedule as paths.} Use one placement or removal per move. White pebbles may be placed freely and require all parents to be present at removal. Start and end empty. An occurrence is a pebble from its placement through its removal. Its justification is the placement move for black, the removal move for white. Draw an arc from each parent occurrence present at a justification to the occurrence being justified. Each arc projects to a graph edge. We count only paths of at most \(d\) edges, hence at most \(d+1\) occurrences. These paths can move either way in time.

Two facts will suffice.

\begin{itemize}
\tightlist
\item
  Choose one occurrence at each sink. Any disjoint paths in the graph to these sinks lift to disjoint occurrence paths ending at the chosen occurrences. Follow each path backwards, taking the required parent at every step. Disjointness holds already in projection.
\item
  Between the justification times at the ends of an arc, its parent occurrence is live at every cut between moves. Thus if a path goes from a justification inside a time interval to one outside, some occurrence is live at a boundary. For the first arc leaving, that occurrence has its own justification inside.
\end{itemize}

\textbf{How many intervals can carry many paths?} Fix \(4b\) chosen sink occurrences as targets. The rank of a consecutive interval of moves is the maximum number of disjoint occurrence paths of at most \(d\) edges from source justifications in the interval to these targets. The targets can lie anywhere. For \(1\le s\le b\), any disjoint collection of intervals of rank at least \(s\) has size at most

\[                         (2d)^{O(b/s)}.                 \tag{1}\]

First isolate every \(\lceil s/2\rceil\)-th target justification as a singleton move. Thus each intervening window has fewer than \(s/2\) targets. Discard intervals meeting an isolated move, at most \(O(b/s)\) of them. There are \(O(b/s)\) windows.

In one window suppose \(b-p\) occurrences are already reserved, live from before its first move until after its last. Initially \(p=b\). From each interval of rank at least \(s\) take \(s\) witnessing paths. Their starting occurrences are distinct from the reserved ones since they justify inside. More than half the paths have a target outside the window. Stop these paths just before the first justification outside. Each prefix ends with an occurrence live at the left or right boundary of the window and avoids all reserved occurrences. At least \(t=\lceil s/4\rceil\) prefixes reach the same boundary. Classify the interval by that side. If \(p<t\), neither class is possible.

For the right class take its earliest interval. From its end to the right boundary, the \(t\) selected prefixes collectively have at least \(t\) live occurrences at every cut, one per path. Indeed each path starts by the end of that interval and reaches the right boundary, even if it doubles back. There are at most \(2t(d+1)\) placements and removals of prefix occurrences. Isolate every \(\lceil t/2\rceil\)-th such move in this suffix. This costs \(O(d)\) more intervals and leaves \(O(d)\) subwindows. At least \(\lceil t/2\rceil\) of the live prefix occurrences at the start of each subwindow stay throughout it, since fewer than \(t/2\) endpoints occur inside. Add them to the reservations. The remaining right-class intervals lie wholly in these subwindows. For the left class start from its latest interval and use the preceding time in reverse.

Recurse separately, reclassifying inside each subwindow. The rank still refers to the original targets. The new prefixes avoid even the newly reserved pebbles, since all their justifications are inside the subwindow. There are \(O(d)\) children and \(O(d)\) discarded intervals per step, with \(p\) dropping by at least \(s/8\) on descent. This proves (1).

\textbf{Count the possible readings of an input.} Assume \(N\ge16b\). Order the \(N\) chosen sink justifications by time and split into batches of \(4b\), ignoring a last incomplete batch. Take the interval from the first to the last move of each batch. Fix one batch and its \(4b\) targets. Among any \(4b\) sources, at least \(2b\) have disjoint occurrence paths starting in this interval to the targets. Indeed lift the \(4b\) disjoint graph paths. At most \(2b\) can start outside, since each such path uses a live occurrence at one of the two boundaries.

Write \(m\) for the number of source justifications in the batch interval. In particular \(m\ge N-4b\), since fewer than \(4b\) sources can lack a path starting inside. Applying (1) with \(s=1\) to singleton moves giving such paths also yields \(\log(N/b)=O(b\log(2d))\).

Put \(k=\lceil 2m/N\rceil\). At least half the sources justify at most \(k\) times in the interval. If \(k>b\) the last logarithmic inequality already gives \(\log(N/b)=O(k^2\log(2d))\). Otherwise take \(s=\lfloor b/k\rfloor\). Partition the batch interval greedily, ending each part when its rank first reaches \(s\). Rank increases by at most one per move, since at most one new starting occurrence is added. Including a possible unfinished part, (1) bounds the number of parts by \((2d)^{O(k)}\).

For each of the less frequent sources record the parts containing its justifications, padding the list to length \(k\) with blanks. No \(4b\) of these sources can have the same list. Their common parts would carry at most \(ks\le b\) disjoint paths in total, against the required \(2b\). Counting lists gives

\[               N/2\le 4b(2d)^{O(k^2)}.\]

Thus \(m=\Omega(N(1+\sqrt{\log(N/b)/\log(2d)}))\). The batch intervals are disjoint, and there are \(\Omega(N/b)\) of them. For \(N<16b\) visiting all sinks alone gives the bound.

\textbf{Where long paths are forced.} Suppose a complete schedule takes at most \(KN^2/b\) moves for fixed \(K\ge1\), with \(b\) and \(R=N/b\) sufficiently large in terms of \(K\). There are \(\Omega(N/b)\) disjoint batches of \(4b\) sinks with the following property. For each such batch one can partition at least \(N/4\) sources into classes of size at least \(\sqrt{Nb}\). From \textbf{any} \(4b\) sources in one class to that batch, \textbf{every} disjoint routing needs at least \(b\) paths longer than \(R^{c/K^2}\) for an absolute \(c>0\).

Indeed at least half the batches have \(m\le16KN\). Run the partition and list argument with \(k=\lceil32K\rceil\) and \(d=\lfloor R^{c/K^2}\rfloor\). It needs no short routing guarantee to construct the lists. For small enough \(c\) there are at most \(R^{1/4}\) different lists. Discarding classes smaller than \(\sqrt{Nb}\) loses at most \(NR^{-1/4}\) sources. Of the short paths in any routing from one remaining class, at most \(b\) start inside the batch after lifting, and at most \(2b\) start outside. This proves the claim.

\subsection{A check against two butterflies}\label{a-check-against-two-butterflies}

The opening of \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=40}{Nordstrom, Section 5.3, March 2015 draft} mentions the butterfly connectors of Section 5.1 as attaining the basic lower bound. This cannot mean \(O(N^2/b)\) throughout the small-space range for the two joined butterflies. Here is a check independent of (1). For that graph the black and black-white times both have order

\[                \frac{N^2}{b}\left(\frac Nb+\log N\right)
                \quad (C\log N\le b\le N).\]

\href{https://cs.brown.edu/people/jsavage/book/pdfs/ModelsOfComputation_Chapter10.pdf\#page=67}{Savage, Chapter 10 notes, p. 527} credits Carlson {[}61{]} with this order for FFT convolution and distinguishes a different algorithm {[}62{]} that replaces the back-to-back subgraphs. We have not checked the exact graph and pebbling conventions in Carlson\textquotesingle s originals.

Take \(N=2^n\). One stage lets a wire either keep or flip one specified bit. Use stages \(1,\ldots,n\) followed by \(m,\ldots,1\), where \(m=n\) for two full butterflies and \(m=n-1\) if the middle stage is shared.

\textbf{Lower bound.} In either half, each component is a butterfly on \(W=N\) or \(W=N/2\) wires. From each of \(r\) distinct designated output justifications in a time interval send one unit backwards, splitting equally at each stage. Lift this flow to occurrences by following parents. At each level a vertex carries at most one unit even after summing over its occurrences, since its two children send at most half a unit each. At the bottom each input carries at most \(r/W\) by uniformity within a component. Flow that leaves the interval in justification time totals at most \(2b\), by the live occurrences at the two boundaries. For a backwards step leaving the interval it is the parent outside that is live there.

Let \(b\le N/16\). Each batch of \(4b\) sinks therefore forces at least \(N/4\) distinct middle wires to justify inside the batch interval. Apply the flow bound to these middle wires through the first half. At least \(N/4-2b\) units stay inside, forcing \(\Omega(N\log N)\) moves in the batch across its levels. Also split the middle justifications into disjoint subintervals of \(4b\) distinct wires each, choosing one move per wire first. Each full subinterval forces at least \(N/2\) source justifications. Thus the same batch costs \(\Omega(N^2/b)\) moves. Sum over \(\Omega(N/b)\) batches. For larger space visiting all ancestors gives the bound directly.

\textbf{Upper bound.} Use the one-butterfly decomposition of \href{https://cs.brown.edu/people/jsavage/book/pdfs/ModelsOfComputation_Chapter10.pdf\#page=21}{Savage, Theorem 10.5.5}. Take \(B=2^t\) comparable to a small constant times \(b\), with \(t\le m\). Group the final outputs by fixing all bits after the first \(t\). The last \(t\) stages then need \(B\) roots, one per prefix of \(t\) bits. Each root heads a binary tree backwards to the middle, varying bits \(t+1,\ldots,m\). Visit roots in prefix order and traverse each tree depth first in bit order, zero before one. The middle requests are exactly lexicographic order on bits \(1,\ldots,m\) with the remaining bit, if any, fixed.

Each aligned block of \(B\) such requests thus lies in one aligned block of at most \(2B\) consecutive outputs of the first butterfly. Compute the latter by splitting off its last \(\log_2(2B)\) stages. The \(2B\) needed roots are trees with \(N/(2B)\) leaves each. Compute them separately and finish the block level by level in \(O(N+B\log B)\) total moves. Retain the requested values until consumed. This works even if a block spans several trees of the second half. Space is \(O(B+\log N)\) including suspended traversals. There are \(O(N/B)\) blocks per final group plus \(O(N+B\log B)\) other moves per group, giving the stated bound. This comparison concerns the graph in the survey. We make no priority claim for the butterfly calculation.

\section{Why offer several routes?}\label{sec:2}

Think of a middle row of \(N/q\) gates. Computing one gate by revisiting \(q\) sources can be affordable. Computing all such gates once costs about \(N\). With space \(b\), we would like to store gates on narrower rows and recompute gates on wider rows. This suggests a cutoff near \(q=N/b\).

There are two traps. Paying even one edge per input for every possible \(q\) at the outside would exceed linear size. Passing through a separate compression at every scale instead could multiply a constant overhead at every step, costing a power of \(q\). We put several alternative crossings at a single level. A path takes only one crossing. To reach later levels, it must instead take a large compression step. We first give the ingredient that makes a step depend only on its ratio.

\subsection{Compressing a small selected set}\label{compressing-a-small-selected-set}

Write \(L(x)=1+\log_2 x\). All lengths and ratios below are powers of four unless otherwise stated. For \(4\le s\le W\) put \(K=W/s\). We need a bipartite graph on \(W\) inputs with at most \(K L(s)^{O(1)}\) ports. Each set of at most \(K\) inputs must have at least as many neighbors. Thus any such set can be injected into ports by Hall\textquotesingle s theorem. Left degree must be \(L(s)^{O(1)}\), even for arbitrarily large \(W\).

Use two ingredients.

\begin{itemize}
\tightlist
\item
  On \(D\) labels we can expand up to \(k\le D\) into \(O(k)\) ports with degree \(L(D)^{O(1)}\). Apply \href{https://arxiv.org/pdf/1212.6104\#page=8}{Teutsch\textquotesingle s Expander Lemma} at the next power of two at least \(k\). This is at most \(D\), and the lemma uses fewer than \(16k\) ports. Two disjoint copies of the right side double the expansion. Bounded values of \(k\) can use complete bipartite graphs.
\item
  On any square number of vertices use the eight moves in \href{https://www.cs.huji.ac.il/~nati/PAPERS/expander_survey.pdf\#page=65}{Hoory, Linial and Wigderson, Theorem 8.2} and add eight labeled stays. The symmetric averaging operator on mean-zero vectors has norm at most \(\sigma=(1+5\sqrt2/8)/2<1\). Laziness removes any issue with negative eigenvalues.
\end{itemize}

Take \(\ell=\lceil A L(s)\rceil\) for a sufficiently large absolute integer \(A\), and \(D=16^{\ell-1}\). If \(W<D\), use the first ingredient directly with \(W\) labels and threshold \(K\), since \(L(W)=O(L(s))\). Otherwise identify the \(W\) inputs with all labeled walks of \(\ell\) positions on \(W/D\) vertices. At a fixed position each vertex sees exactly \(D\) walks by regularity, including walks traversing parallel edges. Give these \(D\) labels their own doubled graph with threshold \(k=\min(D,\lceil 128D/s\rceil)\). Use disjoint port sets for each vertex and position. There are \(O(\ell K)\) ports since \(D\ge s\), and each walk has degree \(L(s)^{O(1)}\).

For a selected set of \(u\le K\) walks mark a vertex at a position if more than \(k\) selected walks visit it there. If \(k=D\) there are no marks. Otherwise the marked fraction at any position is at most \(p=us/(128W)\le 1/128\). A uniform walk encounters marks at every position with probability at most

\[                   p(\sigma+p)^{\ell-1}< u/(2W)\]

for \(u>0\) and \(A\) sufficiently large. Indeed, between two successive marked sets the restricted transition operator has norm at most \(\sigma+p\), by splitting off the constant projection. The two endpoint indicators in uniform norm contribute a factor at most \(\sqrt p\) each.

More than half the selected walks therefore have an unmarked visit. The local expansion doubles the count of selected visits at unmarked positions. Adding over the disjoint port sets proves the required inequality. The graph is built before any selection is known. Enumeration of all the walks and local graphs is polynomial in \(W\).

\textbf{Control the port loads.} If a compressor has \(m\) ports and \(E\) edges, splitting a port into pieces with at most \(a\) incident edges uses at most \(m+E/a\) ports in total and preserves expansion. In particular, with \(a=s\) the port count is still \(K L(s)^{O(1)}\). Round the count up to a power of four. Empty slots can be removed after construction.

\subsection{Which routes actually coexist?}\label{which-routes-actually-coexist}

First let \(N\) be a power of four. A level has \(W=N/P\) inputs and as many outputs. Initially \(P=1\). Put

\[        M=4^{B(1+\log_4 P)^2},\quad S=\min(W,M^2),\]

where \(B\) is a sufficiently large absolute integer. For each \(s=4,16,\ldots,S\) add eight separate copies of the following connection between the level inputs and outputs. Copies share only these endpoints.

Use the compressor of ratio \(s\) from the inputs to a row of ports and its mirror from a second row of ports to the outputs. Call the common row size \(m\). Connect the two rows by a bipartite graph that has an edge between every two subsets of size at least \(K/2\), where \(K=W/s\). Use a power of the lazy walk on \(m\) vertices with mean-zero norm less than \(K/(2m)\). Its degree is at most \((2m/K)^{O(1)}\), hence \(L(s)^{O(1)}\). Indeed, for fractions \(a,b\) the normalized edge count is at least \(ab-\sigma^t\sqrt{ab}\) for the \(t\)-step walk. This works also for \(K=1\).

At most \(4K\) terminals per side remain to be linked on entry to scale \(s\). With \(r\) remaining, inject \(\min(K,r)\) of them on each side into ports of a fresh copy. Match across the two rows greedily until no edge remains. Fewer than \(K/2\) of the injected terminals are unmatched on each side. Thus each copy with \(r\ge K\) routes more than \(K/2\) pairs. Eight copies leave at most \(K\) pairs, and at \(K=1\) none. Only matched paths are retained. The injections and the separate copies ensure disjointness.

If \(S=W\) this finishes the construction. Otherwise there are at most \(W/M^2\) pairs left. Use a separate compressor at \(s=M^2\) on each side to inject them into the terminals of a recursive network of width \(W/M\). For this use, split port loads at \(a=M L(M)^c\) with an absolute \(c\) large enough. Indeed there are \(O((W/M^2)L(M)^{O(1)})\le W/(2M)\) ports before splitting and \(E/a\le W/(2M)\) additional ones, by taking \(c\) and then \(B\) large. Pad to \(W/M\) slots. The recursive call replaces \(P\) by \(PM\). It joins the two injections in some order, which is all the definition requires. A path either descends or crosses directly here. It never takes two direct crossings.

\subsection{Size, degrees and depth}\label{size-degrees-and-depth}

At one level there are \(O(L(S))\) scales, each costing \(W L(S)^{O(1)}\) edges. Since \(L(S)=O(L(P)^2)\), summing over the levels gives \(O(N)\). The \(P\)\textquotesingle s are distinct powers of four and \(\sum_{i\ge0}(1+i)^a/4^i\) converges for every fixed \(a\). The same bound counts vertices.

Replace incoming edges of a vertex by a balanced binary merge and outgoing edges by a balanced binary distribution, with the vertex between them. Retain separate edge wires if needed. Because only one routed path uses an original vertex, all the paths lift. Retain just the union of paths from designated outer inputs to designated outer outputs. This discards unused slots without creating new sources or sinks, since every retained internal vertex has a predecessor and a successor on such a path.

Every path visits constantly many logical vertices per level it enters. Each such level adds \(O(L(S))\) binary depth, charging the two sides of a shared terminal to the corresponding levels. The sum is \(O(L(N))\) because the nonterminal ratios \(M\) multiply to at most \(N\) and the last \(S\) is at most the final width. The construction takes polynomial time, including printing the wires. In the terminal case one need only compare the exponent defining \(M^2\) with \(\log_4 W\).

\subsection{Where to put the memory}\label{where-to-put-the-memory}

Count paths after unfolding a shared computation. A direct crossing at \((P,s)\) has absolute scale \(q=Ps\). From one outer sink there are at most

\[                q L(q)^{O(1)}\]

paths through this crossing back to original sources. Indeed, tracing backwards through an earlier recursive step costs branching at most \(L(M)^{O(1)}\) on the output side and \(M L(M)^{O(1)}\) on the input side. The \(M\) factors multiply to \(P\). The crossing itself costs at most \(s L(s)^{O(1)}\), including the load at a left port and the middle graph. For earlier levels write \(x=1+\log_4 P\). The next \(x\) is \(x+Bx^2\), so the sum of the logarithms of these \(x\)\textquotesingle s up to this level is \(O(\log(2x))\). Thus all polylogarithmic factors together remain \(L(q)^{O(1)}\). The same estimate bounds paths for computing one right port. For one input to a level it holds with \(q=P\).

Binary trees give unique paths through each logical wire. A path reaching this crossing has length \(O(L(q)^2)\). The preceding levels contribute \(O(L(P))\) and the final level may contribute \(O(L(P)^2)\), including fan-out trees. A depth-first traversal takes at most a constant times the number of paths times their maximum length plus one in moves, including cleanup. Indeed, every node in its unfolded tree is on a root-to-leaf path. Its extra space is at most the binary depth plus a constant, retaining one completed sibling per active call. Already held values are reused and never erased by a caller that did not create them.

Choose a threshold \(Q\ge2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At the first level with \(P\ge Q\), if any, compute and keep its input terminals one by one from the outside. Then compute this entire inner network once in topological order, keeping its outputs. The preceding value of \(P\) is below \(Q\), so \(L(P)=O(L(Q)^2)\) at this first inner level. The \(N/P\) input traversals together take \(N L(Q)^{O(1)}\) moves. The whole inner graph costs at most \((N/Q)L(Q)^{O(1)}\) places and moves, by the size sum starting at that level. At shared terminals the outer wires belong to the outer traversal. Only the terminal values are shared.
\item
  At levels with \(P<Q\) precompute and hold each right port whose \(q\ge Q\). Its inputs use only the source side and its own crossing. The number at each such scale is at most \((N/q)L(q)^{O(1)}\) and the time per port is \(q L(q)^{O(1)}\). There are at most \(L(Q)^{O(1)}\) level-scale pairs, each with \(L(q)=O(L(Q)^2)\). Total time is \(N L(Q)^{O(1)}\) and peak storage for these ports is \((N/Q)L(Q)^{O(1)}\).
\item
  Compute each outer sink separately by depth-first traversal stopping at stored values. A path reaching a source uses a crossing with \(q<Q\). A path stopping at a stored right port or inner output pays only the outward distribution, with at most \(L(Q)^{O(1)}\) paths and length \(L(Q)^{O(1)}\) through those levels. In particular no input-side factor \(s\) is paid on a stopped crossing. Erase temporary pebbles after each sink and finally clear all storage.
\end{enumerate}

Thus the total time is \(NQ L(Q)^{O(1)}\) and space is \(O(\log(2N))+(N/Q)L(Q)^{O(1)}\) with absolute constants. Take \(Q=A R L(R)^h\) for a sufficiently large fixed integer \(h\) and then a sufficiently large \(A\). Since \(L(Q)=O_{A,h}(L(R))\) and powers of \(A\) dominate powers of \(\log A\), storage fits in half the budget. The remaining half covers the traversal stack for \(b\ge C\log(2N)\). If \(Q>N\) there is no need to store anything.

Finally pad a general \(N\) up to the next power of four, keep \(N\) terminals on each side and retain exactly the vertices and edges on paths between the selected terminals. All required routes survive. Restrict the schedule to these vertices. The padding changes \(R\) by at most a factor four. Use a single edge at \(N=1\).

\subsection{Stacking the same network}\label{stacking-the-same-network}

A stronger interface falls out of the schedule. With \(C\log(2N)\le s\le N\) places and \(r=N/s\), we can first build a permanent table in at most \(NF\) moves, then visit \textbf{any} requested output and restore just the table in at most \(F\) moves, where \(F=C_1rL(r)^{C_2}\). The table consists of the stored values in steps 1 and 2. Step 3 has a separate bound per output. A requested output can be held until its caller is done and then erased. Increase \(C_1\) to cover this cleanup.

Connect \(d\) copies in series by individual edges from the outputs of one copy to the inputs of the next. For \(C'd\log(2N)\le b\le N\) there is a complete black pebbling in space \(b\) and time

\[         N\left(C_3(dN/b)L(dN/b)^{C_4}\right)^d .\]

Give each copy \(s=\lfloor b/d\rfloor\) places. Build its table only after building all earlier tables. Each input placement after layer one calls for one output in the preceding layer, places the new input, then restores the earlier table. Calls use disjoint budgets. Thus an output call at layer \(j\) costs at most \((2F)^j\) by induction, and building that table costs at most \(N(2F)^j\). Sum the geometric series, visit the final outputs and erase all tables. No batching or simultaneous retention of requested outputs is assumed.

For \(b\le N/20\) compare the lower bound \(N(dN/(64b))^d\) of \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=77}{Lengauer and Tarjan, as stated in Nordstrom, Theorem 10.4}. The logarithmic loss is \textbf{per layer}. It is not a single polylogarithmic factor uniform in \(d\).

\section{Can we remove the logarithms just by choosing better tables?}\label{sec:3}

In \textbf{any} \(N\)-superconcentrator let \(P(t)\) be the minimum number of reachable input-output pairs left after deleting at most \(t\) vertices anywhere, including terminals. A deleted terminal belongs to no surviving pair. Write \(R=N/b\), assume \(R\) sufficiently large and \(b\ge(\log R)^2\). Set \(m=\lceil 2\log_2\log R\rceil\) and \(b_i=2^i b\). Then

\[ \sum_{i=0}^m \sqrt{b_i P(b_i)}=\Omega(N\log R).\]

By Cauchy-Schwarz, the average of \(b_iP(b_i)/N^2\) is at least of order \((\log R/\log\log R)^2\). The minimizing tables can be unrelated. For each budget fix one table after setup. Require a separate visit to every output starting from that table alone, even if setup already visited the output. In this black pebbling model every surviving input for that output must be placed. This follows backwards along a surviving path. Pinned outputs are free in this estimate. We count each pair once, regardless of path multiplicity. The bound does not price data carried dynamically from one output to the next.

\textbf{Proof.} Use natural logarithms except where indicated. Write \(P_i=P(b_i)\). If \(P_0>N^2/4\), the first summand alone suffices. Otherwise delete an optimal initial set of \(b\) vertices, padding if necessary. The remaining reachability relation meets every rectangle with \(b+1\) inputs and \(b+1\) outputs, since at least one disjoint path survives.

Fix all choices before the random weighting below. Successively delete optimal sets for \(b_1,\ldots,b_m\), also keeping all earlier deletions. Just before removing a vertex, record the rectangle of inputs reaching it times outputs reachable from it, allowing zero-length paths. This rectangle lies in the then current relation. Every lost pair lies in a recorded rectangle, even though other pairs in that rectangle may still have alternative paths. Consequently at stage \(i\) there are at most \(b_i\) rectangles with union size at most \(P_{i-1}\). The final relation has at most \(P_m\) pairs.

\textbf{Pay once for overlaps.} Start each terminal with weight one. For a rectangle with current left and right weight sums \(x,y>0\), choose its left side with probability \(x/(x+y)\) and its right side otherwise. Multiply the chosen weights by the reciprocal of their selection probability and zero the other side. Do nothing if a side has zero weight. Total weight stays \(2N\). For any opposite pair, its expected weight product stays one until the first rectangle containing both, when it vanishes forever. Indeed, on each earlier step at most one factor is affected and that factor is conditionally unbiased. Thus \(\mathbb E[xy]\) counts precisely the pairs first covered at this rectangle.

Let \(H=\sum_v w_v\log w_v\), with zero contribution at zero. The conditional expected increase equals

\[      x\log(1+y/x)+y\log(1+x/y)\le 2\sqrt{xy},\]

using \(\log(1+t)\le\sqrt t\). Jensen and Cauchy-Schwarz give

\[             \mathbb E H\le 2\sum_{i=1}^m\sqrt{b_iP_{i-1}}.\]

This adapts random side deletion as in \href{https://arxiv.org/pdf/1201.1377\#page=4}{Dutta and Radhakrishnan, Theorem 9}. The changing weights charge the union instead of summing rectangle areas with multiplicity.

\textbf{Test the uncovered pairs.} Before truncation the expected product of the two total shore weights is at least \(N^2-P_0\). Erase weights above \(U=R^{1/4}\). Every nonzero weight was at least one, so the erased mass is at most \(H/\log U\). For the resulting totals \(X,Y\) this gives

\[  \mathbb E[XY]\ge 3N^2/4-2N\mathbb E[H]/\log U.\]

Let \(Z\) be the sum of weight products on the final relation. Then \(\mathbb E Z\le P_m\). Every pair of positive weight in the initial post-deletion relation must still belong to the final relation, because it escaped all rectangles.

If \(X>bU\), choose \(b+1\) distinct positive left terminals one at a time with minimum neighbor weight in the final relation. Each has neighbor weight at most \(Z/(X-bU)\) by averaging over the remaining left weight. Their neighbors cover all but at most \(b\) positive right terminals by the initial rectangle property. Hence \((X-bU)(Y-bU)\le (b+1)Z\), and in all cases

\[                XY\le (b+1)Z+2NbU .\]

The last error is \(o(N^2)\). Thus either \(bP_m=\Omega(N^2)\), which suffices by \(2^m\ge\log^2 R\), or \(\sum_{i=1}^m\sqrt{b_iP_{i-1}}=\Omega(N\log R)\). Use \(b_i=2b_{i-1}\) to finish.

\textbf{Depth two as a check.} Consider inputs, one row of gates and outputs, subdividing any direct wire once. Write \(z_i\) for the square root of indegree times outdegree at middle gate \(i\), sorted in decreasing order and padded with zeros. Then

\[            \sum_i z_i=\Omega(N\log^2 N/\log\log N).\]

Indeed, partition the dyadic budgets from \(N^{1/3}\) to \(N^{2/3}\) greedily into the windows above, discarding an unfinished last window. Each has \(O(\log\log N)\) terms and contributes \(\Omega(N\log N)\) to the sum of \(\sqrt{bP(b)}\). Deleting the first \(2^j\) gates gives \(P(2^j)\le\sum_{i>2^j}z_i^2\). Therefore

\[ \sum_j\sqrt{2^jP(2^j)}
 \le \sum_j\sum_{k\ge j}2^{(j+k)/2}z_{2^k}
 \le O(1)\sum_{k\ge0}2^k z_{2^k}
 \le O(1)\sum_i z_i .\]

The first inequality groups the tail into dyadic blocks. The last charges each block\textquotesingle s first value to the preceding block. This recovers the sharp edge order by arithmetic mean, while charging each gate its geometric mean. The balanced hubs in the next construction attain this order on the core\textquotesingle s own terminals. Compare \href{https://arxiv.org/pdf/1201.1377\#page=10}{Dutta and Radhakrishnan, Theorems 11 and 12} on total size and shore averages. We claim no separate priority for this application.

\subsection{Matching the obstruction, including the cost of building the table}\label{matching-the-obstruction-including-the-cost-of-building-the-table}

The order of this lower bound is sharp in the middle range. For large powers of two \(N\) there exists one linear-size, logarithmic-depth superconcentrator of binary degrees with fixed-table black time

\[       O\left(\frac{N^2}{b}
         \left(\frac{\log N}{\log\log N}\right)^2\right)
       \quad (N^{1/3}\le b\le N^{2/3}).\]

This construction is probabilistic. It need not coincide with the explicit family. We adapt the use of many hub sizes in \href{https://www.math.tau.ac.il/~amnon/Papers/RT.siam00.pdf\#page=9}{Radhakrishnan and Ta-Shma, Section 3.1}.

Let \(P\) be a power of two comparable to \(\log^3 N\), put \(M=N/P\) and \(D=\lceil A\log N/\log\log N\rceil\) for a large constant \(A\). A balanced map from \(W\) points onto \(W/q\) points has exactly \(q\) preimages of every point. Choose it uniformly by permuting the domain. Four independent maps have positive probability of satisfying Hall up to \(\delta W\) for \(q=2\) and up to \(W/P^3\) for \(q=P\), for sufficiently small fixed \(\delta>0\) and large \(P\). Indeed, the probability of failure for some set of size \(r\) is at most

\[ \binom Wr\binom{W/q}r (qr/W)^{4r}
 \le (e^2 q^3 (r/W)^2)^r.\]

Sum over \(r\) in the stated range. Choose successful gadgets separately.

There are two branches sharing only the outer terminals.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Reduce the unmatched demand to at most \(N/P^3\). Starting at width \(W=N\), put a constant number of perfect matchings across this width so every two subsets of size at least \(\delta W\) see an edge. Such a union exists since \(c\) random matchings miss any such pair with probability at most \(\exp(-c\delta^2 W)\), against at most \(4^W\) choices. Match greedily, inject the two remaining sets separately into half-width using the four-map gadget and repeat. Stop at width \(N/P^3\), dropping paths not yet joined. This branch uses \(O(N)\) edges. Its bounded branching over \(O(\log P)\) levels costs only \(\log^{O(1)}N\) moves per outer output.
\item
  Route those remaining original terminals by four-map gadgets into and out of an \(M\)-by-\(M\) core. At each width \(h=M,M/2,\ldots,1\), use \(h\) fresh hubs and \(D\) independent balanced maps from each shore onto these hubs, oriented forward on the left and reversed on the right. Add an identity matching between the shores. This costs \(O(MD\log M)=O(N)\) edges.
\end{enumerate}

For fixed sets of size \(r\le M/2\) on the two core shores and \(2r\le h\le r\sqrt{\log N}\), the probability either shore hits at most three quarters of the hubs is at most \(2\cdot 2^h(3/4)^{Dr}\le\exp(-\Omega(Dr))\). On success there are at least \(r\) common hubs. If \(r\le M/\sqrt{\log N}\) there are \(\Omega(\log\log N)\) independent widths in this range, enough to sum the failure bound over \(N^{2r}\) choices and all such \(r\) for large \(A\). For larger \(r\) use \(h=M\) alone, since the log of the number of choices is at most \(2r\log(eM/r)=O(r\log\log N)\).

The common hubs guarantee disjoint paths by the vertex cut theorem with terminals deletable. After deleting \(t<r\) terminals, at least \(r-t\) remain per side and hence at least \(r-t\) common hubs would also need deletion. For \(r>M/2\) first match the intersection by identity edges. The leftover sets have size at most \(M/2\). Convert to binary trees as above. The core has a constant number of logical layers and hence binary depth \(O(\log N)\).

\textbf{Account for all moves.} Store all hubs with \(h\le b/4\), fewer than \(b/2\) in total. Supplying one outgoing wire of a core input costs \(O(P+\log(D\log M))=O(P)\) moves including traversal of its distribution tree, since it has \(4P\) incoming wires from bounded-degree sources. At \(j=M/h\) a hub has \(Dj\) incoming wires. A requested outgoing wire costs \(O(PDj)\) if unpinned, including merge and distribution, or \(O(\log N)\) if stored. Building all stored values therefore costs \(O(ND\log M)\) moves. For one core output sum over its \(D\) incoming wires at each width, plus the identity and a path of length \(O(\log P)\) through the distribution tree with \(4P\) leaves:

\[ O\left(P+D\log^2 N+PD^2\sum_{j<4M/b}j\right)
    =O(ND^2/b),\]

where the sum is dyadic. Each outer output uses four such calls plus the first branch. Polylogarithmic additive costs are absorbed since \(N/b\ge N^{1/3}\). Include removals in each traversal and leave only the table after each output. The extra stack uses \(O(\log N)\) places, which fit in the remaining budget. Thus the bound counts actual moves, not just surviving pairs.

\subsection{Does the advantage of changing memory require long chains?}\label{does-the-advantage-of-changing-memory-require-long-chains}

No. On the preceding logarithmic-depth family a compatible choice of binary merges gives dynamic black time \(O((N^2/b)\log N)\) throughout the same middle range. This is smaller than the necessary fixed-table time at some budgets by a factor tending to infinity.

At each core output chain together the \(D\) incoming values at a width in increasing hub order, then chain the width totals together and include the identity. This adds at most \(D+O(\log M)\) depth along a path, since only one within-width chain occurs on it. The fixed-table schedule still evaluates the same incoming wires once per call with logarithmic stack.

Retain the narrow hubs as before. For a batch of \(\Theta(b)\) outer outputs with sufficiently small constant, form the at most four required core outputs per outer output together. At each width deliver requested hubs in order, holding just the current two chain values per active core output. Compute each distinct requested hub once at this width. Distribution to all requesters via individual paths costs at most \(O(bD\log^2 N)\) moves across the widths. Other than these deliveries the unpinned hubs cost per batch at most

\[  O\left(\sum_{h>b/4}\min(h,4bD)\frac{ND}{h}\right)
    =O(ND\log(2D))=O(N\log N).\]

Indeed \(O(\log(2D))\) dyadic widths precede the geometric tail. All additive costs per requested terminal, including the identity, distribution, first branch and outer merge, are polylogarithmic and hence absorbed for \(b\le N^{2/3}\). The narrow hub table uses at most half the budget, leaving space for the accumulators, completed outputs and traversal stack. This proves the bound after summing over batches.

\section{Changing the table attains the lower bound in the middle range}\label{sec:4}

\textbf{Middle budgets.} There are constants \(C,H\) and, for every large \(N\), a single linear-size binary-degree superconcentrator with black time \(O(N^2/b)\) simultaneously for

\[             C\log N\le b\le N/(\log N)^H .\]

This time we allow large depth and use existence rather than an explicit construction. The classical black-white lower bound matches. On this same family a fixed table with fresh evaluation per output must pay the preceding extra factor at some budgets.

\textbf{Why redesign the two sides differently?} We want one batch of order \(b\) outputs to need only \(O(b)\) intermediate values at a time. Give neighboring outputs the same choices. This would seem to hurt expansion. We compensate by giving the inputs so many choices that they miss almost nothing. Now a single pass through the inputs can build the whole requested list of intermediate values.

Use the two branches above with the following changes. Take \(D\) a power of two comparable to \(\log N\) and \(P\) a power of two comparable to \(D^6\). Keep \(M=N/P\). On the output side of the second branch use four balanced maps from the \(N/D\) groups of size \(D\) to the \(M/D\) core groups, preserving position within each group. This works for \(N/P^3\) arbitrary terminals. Apply Hall separately to each position, since the preceding failure bound now has base at most \(e^2 D^2/P^3=o(1)\). Keep the ordinary four maps at the input. We again start with \(N\) a power of two.

Keep the identity edges in the core. Use only hub widths \(h=M,M/D,M/D^2,\ldots\) while they are positive integers. For any \(1\le r\le M/2\) take the last width \(h\ge 2r\), so \(h<2Dr\). Use a sufficiently large integer \(A\).

\begin{itemize}
\tightlist
\item
  At the input shore use \(AD^2\) independent balanced maps to the hubs at each width. Every \(r\)-set must miss fewer than \(\lceil r/2\rceil\) hubs at its chosen width. For fixed terminals and a fixed forbidden set of that size the probability of missing it is at most \(\exp(-AD^2r^2/(2h))\le\exp(-ADr/4)\). Sum over at most \(N^{2r}\) choices and all \(r\).
\item
  At the output shore take \(A\) independent balanced maps from the \(M\) individual slots to the \(h\) hubs. Give each output in a group the union of all choices of its \(D\) slots. Every \(r\)-set must have more than \(\lfloor 3r/2\rfloor\) neighbors at its width. It suffices to check any \(t=\lceil r/D\rceil\) whole groups. The failure probability at this \(r\) is at most, for \(u=\lfloor 3r/2\rfloor\),

  \[     \binom{M/D}{t}\binom hu (u/h)^{ADt}.\]

  Here \(t\log(eM/(Dt))=O(Dt)\), \(u\le 3Dt/2\) and \(\log(h/u)\ge\log(4/3)\). Thus for large \(A\) the bound is at most \(\exp(-3Dt)\), summable with sum \(o(1)\).
\end{itemize}

These events hold together with positive probability. At least \(r\) hubs are common. The same cut argument works even when the surviving terminal sets use a different width after some endpoints are deleted. The size is \(O(N+MD^2\log M)=O(N)\) before and after degree reduction.

\textbf{One sweep per batch.} At each hub replace the incoming merge by a chain ordered by core input index, with ties ordered by wire. Order each input distribution tree\textquotesingle s leaves to respect those ties. Use balanced trees elsewhere. Divide the outer outputs into batches of \(B\) consecutive terminals in whole groups, taking \(B\) a multiple of \(D\) comparable to \(b/c\) for a sufficiently large constant \(c\). Allow a short last batch. Each batch needs at most \(4B/D\) core groups, hence at most \(4AB\) distinct hubs at any width.

For all widths \(h\le BD^3\) together the batch needs \(O(B)\) hubs. Widths below \(B\) sum to at most \(2B\), and there are at most four others by the spacing. Produce these requested hubs simultaneously. Sweep the \(M\) core inputs in order, forming each from its \(4P\) wires in \(O(P)\) moves. Traverse its distribution tree once, visiting desired wires in the prescribed tie order, and advance each affected chain. One current value per requested hub suffices, plus constant temporary places and one traversal stack. The total work is \(O(N)\) since even all distribution trees together have \(O(N)\) edges. Retain the completed hubs until this batch ends.

For wider rows \(h>BD^3\), recompute a hub on each request. A single hub takes \(O(PD^2 M/h)\) moves by streaming along its chain with one accumulator. This includes forming each input and following its distribution path of length \(O(\log(D^2\log M))\). A core output requests at most \(AD\) wires per width. Therefore the extra work per outer output from wide hubs is at most

\[           O\left(ND^3\sum_{h>BD^3}1/h\right)=O(N/B).\]

All distribution paths towards the output, the identity, the final merges and the first branch add \(\log^{O(1)}N\) per outer output, also \(O(N/B)\) for sufficiently large \(H\). Held hubs stop recursion. A chain is traversed forward, never by recursing down its full length. Only a constant number of balanced tree traversals nest, using \(O(\log N)\) places. Choose \(c\) and then \(C\) large enough for the \(O(B+\log N)\) places to fit. Erasing intermediate values and the batch table costs at most as many moves as creating them. Thus \(O(N/B)\) batches of \(O(N)\) moves suffice. Padding and restriction as before handle general \(N\), adjusting constants.

Taking \(b=\lceil\sqrt N\rceil\) at the start of the table lower bound puts that entire window in the dynamic range. Thus there is a separation at some budgets on this very graph, without assuming that one table fits all budgets.

\subsection{One constant through linear space}\label{one-constant-through-linear-space}

\textbf{All budgets at polynomial depth.} For any fixed \(\epsilon>0\) there exist linear-size binary-degree superconcentrators of depth \(O_\epsilon(N^\epsilon)\) with black time \(O_\epsilon(N^2/b)\) simultaneously for \(C_\epsilon\log(2N)\le b\le N\).

An unbounded number of branches would each use linear size. Even if the wires were free, a batch could pay to read the input once per branch. Let them tap the same trees. Now a single deletion might damage many branches. We choose one scale \textbf{after} seeing how many terminals survive. The schedule needs at most two costly scales, chosen instead by batch size.

\textbf{Scales.} Start at \(Q=N\), a large power of two. Put

\[ D=2^{\lceil\log_2\log_2 Q\rceil},\quad P=D^6,\quad M=N/P.\]

Pass to \(Q'=P^3\) and stop before the first \(Q\) below a sufficiently large absolute constant. The successive \(P\)\textquotesingle s decrease at least geometrically. Use the first branch of the fixed-table construction down to width \(N/Q_{\rm stop}\), where \(Q_{\rm stop}\) is the omitted value. Its cost per output is bounded by a constant. At most \(N/Q_{\rm stop}\) original terminals per side remain unmatched.

For each retained scale take just the asymmetric hub core with \(M\) ports per side. Omit the identity and keep widths \(h\ge2N/Q\). Any sets of \(v\) ports on each side have at least \(v\) common hubs whenever

\[                      N/Q\le v\le N/P^3 .\]

Indeed the last width \(h\ge2v\) is retained. In the input estimate replace \(N^{2v}\) by \((2eQ)^{2v}\) since \(M/v,h/v\le Q\). In the output estimate \(M/(D\lceil v/D\rceil)\le Q\). Thus the same sums are small for large \(A\). Choose cores separately. Together they cost \(O(\sum_Q MD^3)=O(N)\) wires.

\textbf{Spread the outputs locally.} Put \(L=\max D\). For each group of \(L\) outer outputs take a private linear-size superconcentrator on \(2L\) inputs, using \(L\) of its outputs. Call the inputs sockets, numbered 1 to \(2L\) within each group. This lets us choose positions after a cut. The first branch feeds the outer outputs separately.

\textbf{Share the trees.} Use eight independent permutations of the \(N\) inputs, one per lane. In each order form a balanced binary merge tree. At scale \(P\), consecutive blocks of \(P\) leaves give \(M\) nodes. Connect node \(i\) in every lane to core input \(i\). The trees continue past these taps.

In reverse, use eight permutations of the \(N/L\) socket groups, preserving position. Build a tree for each lane and position. Blocks of \(2P\) leaves give \(M/(2L)\) nodes per position. Across positions this gives \(M\) nodes per lane. Feed each from the corresponding core output, numbering the ports in consecutive groups of \(2L\). Orient toward the sockets. A node can receive both its tap and a value from higher up. All divisions are exact for large \(N\). Trees and taps cost \(O(N)\).

\textbf{Two representatives.} At every scale require expansion by two to core ports for sets of at most \(N/P^3\) inputs. On the other side require expansion by two to port groups for at most \(\lceil N/(LP^3)\rceil\) socket groups. For \(W\) objects grouped in blocks of \(q=P\) or \(2P\), failure at size \(r\) costs at most

\[ \binom Wr\binom{W/q}{2r}(2qr/W)^{8r}
 \le [C q^6 (r/W)^5]^r .\]

Here \(r/W\le 2/P^3\). Summing gives \(O(P^{-9})\) per scale, so some permutations work simultaneously, despite dependence between scales.

\textbf{Test an arbitrary cut.} For \(u\) unmatched pairs delete fewer than \(u\) vertices. First count deletions of outer inputs and of vertices in the local networks including their terminals and outer outputs. If this costs \(a\), put \(v=u-a\). Choose \(v\) undeleted inputs. In a group with \(t\) requested outputs and \(e<t\) local deletions at least \(2L-e\) sockets can still reach a requested output. Otherwise link \(e+1\) failing sockets to \(e+1\) requested outputs disjointly before deletion. Thus each such group can supply \(t-e\) sockets. Choose \(v\) in total, using each position at most \(\lceil v/L\rceil\) times. Before each choice at least \(L\) positions remain available in that group, so take a least used one among them.

Choose a scale containing \(v\) in its displayed interval. By Hall each chosen input gets two representatives, all \(2v\) ports distinct. Do the same backwards from the selected sockets, applying Hall separately at each position. On each shore these paths are disjoint except at their starting terminals. Distinct nodes at one tree level have disjoint leaf sets, and different lanes have separate trees. Fewer than \(v\) deletions remain. At least \(v\) ports on each side are still accessible. Their \(v\) common hubs cannot all have been removed. Thus there is no such cut. Menger supplies all paths together without having to coordinate paths chosen at different scales.

Reduce degrees \textbf{after} this argument by binary merges and distribution trees. Disjoint paths lift since each old vertex is used at most once. Trim unused branches. Use the explicit logarithmic-depth networks above locally.

\textbf{Pay only for the active scales.} Take batches of \(B\) outputs in whole local groups, with \(B\) a multiple of \(L\) comparable to \(b/c\) for a sufficiently large constant \(c\). Allow a short last batch. Put \(R=N/B\), which can be taken larger than any necessary absolute constant. A batch requests \(O(B)\) ports per scale, in whole groups of \(2L\), hence of \(D\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Store the small cores\textquotesingle{} boundaries.} Where \(P\ge R\), the sum of port counts is \(O(B)\). Sweep the input trees once, retaining all these taps. Compute each core from its saved inputs, traversing each input distribution tree once in wire order and retaining the outputs. Its fewer than \(2M\) hubs fit. Deliver each wire by a path of length \(O(\log Q)\) from its hub since the fan-out is \(O(DM/h)\). This takes \(O(MD^3)\) moves per scale. Propagate these outputs down the socket trees to the smallest block size \(2P\) in this class. Continue to the smallest dyadic block size at least \(2R\), stopping before any smaller tap. All these levels together have \(O(B)\) nodes. Retain the last level.
\item
  \textbf{Sweep the active cores.} Where \(P<R\) and \(Q>\sqrt R\), apply the preceding batch algorithm separately. There are at most two such scales. After the first, the next \(Q\) is below \(R^3\) and the one after that at most \((6\log_2 R)^{18}\). One core input costs \(O(P)\) by traversing eight subtrees. Taps higher in an input tree are descendants and need no computation. Thus the \(O(N)\) sweep applies, including wide-row recomputations. Here we cannot absorb an arbitrary power of \(\log N\) per requested port. There are \(O(\log Q)=O(D)\) widths and \(O(D^2)\) wires per port. Each delivery costs \(O(\log Q)\) moves. Thus even the merges and deliveries together cost \(O(D^3)=O(R)\) per port since \(D^6=P<R\). Keep the \(O(B)\) requested outputs per active scale.
\item
  \textbf{Recompute the rest.} For \(P<R\) and \(Q\le\sqrt R\), a core output asks for \(O(D)\) hubs per width. Each hub needs \(O(D^2 M/h)\) inputs at \(O(P)\) moves each, including input distribution. Summing over \(h\ge2N/Q\) and adding delivery costs gives \(O(D^3 Q)\) per output. Summed over these scales this is \(O(R)\) since the \(Q\)\textquotesingle s decrease geometrically and \(D^3=O(\sqrt Q)\). Follow each requested socket path from its stored boundary or first tap. There are \(O(\log(2R))\) edges left per path. Finish the local networks by a forward sweep in \(O(L)\) space and moves per group and merge with the first branch.
\end{enumerate}

\textbf{Shorten the chains.} For a fixed integer \(l\ge1\) give each hub \(l\) levels of ordered merges of fan-in at most \(\lceil(C_0N)^{1/l}\rceil\), where \(C_0N\) bounds all wire counts. Implement each merge by a binary chain. Stream leaves in the same order as before, holding one partial result per level. Suppress unary merges. This uses \(O(l)\) places per active hub and linear work in its wires. A graph path uses only one hub, so depth is \(O(lN^{1/l}+\log N)\). Other traversals use \(O(\log N)\) stack space. Choose \(l\ge1/\epsilon\) and then \(c,C_\epsilon\) large enough. The \(O(N/B)\) batches cost \(O(N)\) each including erasures. Padding and restriction as before prove the theorem.

\section{Matching the depth bound}\label{sec:5}

\begin{statementblock}{Theorem}{upper}{Matching the price of depth}

For \(d\ge\log_2(2N)\) there exists one \(N\)-superconcentrator of linear size, binary degrees and depth \(O(d)\) admitting complete black pebblings in

\[        O\left(\frac{N^2}{b}
             \left(1+\sqrt{\frac{\log(N/b)}{\log(2d)}}\right)\right)\]

moves simultaneously for \(C\log(2N)\le b\le N\). All constants are absolute. The graph depends on \(N,d\). For integer \(d\) it can be sampled in randomized polynomial time with failure probability \(N^{-\Omega(1)}\). There is no claim that the sample comes with a certificate.

\end{statementblock}

Taking \(d=\log_2(2N)\) gives overhead \(O(1+\sqrt{\log(N/b)/\log\log(4N)})\). At \(d=N^\epsilon\) the constant is \(O(1+1/\sqrt{\epsilon})\).

\textbf{Where to spend two factors of the same size.} Suppose a row has about \(b\) hubs. Shortening its merges to \(k\) levels of chains would require about \(kb\) places to sweep it. Instead split it into \(k\) banks and sweep one bank at a time. Now \(k\) partial values per requested hub fit. The other benefit is that each bank can use its own partition of the inputs into bins. If a set of inputs collides badly in one partition, we have \(k-1\) others to try. This permits a large initial compression by ordinary binary trees. Those trees are evaluated one at a time, costing only \textbf{one} traversal stack per sweep. For width \(h\) the remaining load per hub is polynomial in \((N/h)^{1/k}\) and \(\log Q\). We can handle it with \(O(k)\) levels of short chains once \(k^2\log(2d)\ge\log(N/h)\).

\subsection{A row that survives deletions}\label{a-row-that-survives-deletions}

Keep the preceding scales \(Q,D,P,M\), shared trees, local networks and first branch. Change only the cores. Retain the widths \(M,M/D,\ldots\) down to \(h\ge8N/Q\). For a demand \(N/Q\le v\le N/P^3\) the last width \(h\ge8v\) satisfies

\[                  8v\le h<8Dv.\]

It exists since \(M\ge8N/P^3\). For this row put \(H=N/h\) and take \(k\) the least power of two at least \(\max(1,\sqrt{\log H/\log(2d)})\). If \(h\le D\) instead use \(k=1\). In either case \(k\le D\) for large \(Q\), since \(H\le Q\). Thus \(k\) divides both \(D\) and \(h\).

Split the \(h\) hubs equally into \(k\) banks. For \(h>D\) put

\[ W=\min\left(M,\ h\,2^{\lceil 64(\log_2 H)/k\rceil}\right).\]

For \(h\le D\) put \(W=M\). All balanced maps below are independent and uniform. Use a sufficiently large absolute integer \(A\).

\begin{itemize}
\tightlist
\item
  In each bank map the \(M\) core inputs to \(W\) private bins by one balanced map. When \(W=M\) use the inputs themselves, with no new vertices. From the bins use \(AD^2\) balanced maps to the \(h/k\) hubs of that bank.
\item
  Split each group of \(D\) output slots evenly among the banks. From the \(M/k\) slots assigned to a bank use \(A\) balanced maps to its \(h/k\) hubs. As before, join each hub so chosen to \textbf{all} outputs of the group.
\end{itemize}

For every admissible \(v\) require the following at its chosen row.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every \(v\) inputs hit at least \(v/2\) distinct bins in at least three quarters of the banks.
\item
  In every bank any \(\lceil v/4\rceil\) bins miss fewer than \(\lceil v/k\rceil\) hubs.
\item
  In any \(\lceil k/2\rceil\) banks every \(v\) outputs together see more than \(3v\) hubs.
\end{enumerate}

To check the first condition suppose \(W<M\), which implies \(k>64\) since \(M/h\le H\). The probability of hitting fewer than \(v/2\) bins in one bank is bounded by \((ev/W)^{v/2}\), by choosing \(\lfloor v/2\rfloor\) bins and using sampling without replacement. For \(v=1\) failure is impossible. The union bound at \(v\) is at most

\[  \binom Mv 2^k(ev/W)^{kv/8}
   \le (8eDH)^v 2^k(e/8)^{kv/8} H^{-8v}.\]

Here \(H\ge P=D^6\), and \(2^k(e/8)^{kv/8}\) is bounded by \(2^k\). To absorb this last factor even for small \(v\), use \(k\le 2(1+\sqrt{\log_2 H})\). The bound is at most \(H^{-4v}\) for sufficiently large \(Q\).

For the second condition the probability of missing a fixed forbidden set for fixed bins is at most

\[  \exp\left(-AD^2\lceil v/4\rceil\lceil v/k\rceil k/h\right)
          \le \exp(-ADv/32).\]

The logarithm of the number of choices of bins, forbidden sets and bank is \(O(Dv)\) since \(W/v\le Q\), \(h/v<8D\) and \(k\le D\). This includes \(v<k\), when every hub in the bank must be hit.

For the third condition check \(t=\lceil v/D\rceil\) whole output groups. Fix \(j=\lceil k/2\rceil\) banks. If \(3v\) specified hubs contain all their choices, with \(u_i\) of these hubs in bank \(i\), the probability is at most

\[  \prod_{i=1}^j (ku_i/h)^{ADt/k}
      \le (6v/h)^{ADt/2}.\]

This uses the arithmetic mean bound and \(6v/h\le3/4\). Sum over at most \(2^k\binom{M/D}t\binom h{3v}\) choices. The first two factors have log \(O(Dt)\) since \(M/(Dt)\le Q\). The third has log \(O(Dt\log(h/(6v)))\), using \(v\le Dt\). Taking \(A\) large gives failure at most \(\exp(-3Dt)\). All three bounds sum to less than one over \(v\) for a large enough stopping threshold. Choose cores separately.

\textbf{Why the new vertices are safe.} In the shared-tree cut argument take the \(v\) accessible ports on each side. There are fewer than \(v\) remaining deletions, even counting ones already spent on the trees. When \(W=M\) there are no bin vertices to delete. Otherwise fewer than four banks can lose at least \(v/4\) bins each. Since \(k>64\) in this case, at least \(\lceil k/2\rceil\) banks still have \(\lceil v/4\rceil\) accessible bins apiece. Before hub deletions these banks miss fewer than \(v\) hubs in total from the input side, by condition 2. On the output side they see more than \(3v\) by condition 3. Fewer than \(v\) hub deletions cannot separate them. This proves the required path after every cut. As before reduce the degrees only afterwards.

\textbf{Why one random draw suffices.} The local networks can even be obtained without the explicit expander inputs. Apply the first branch on \(2L\) terminals down to width one, joining that last pair. At each width choose the matchings and half-width maps separately by conditional expectation. The union bounds above give expected counts below one for the forbidden pairs of sets, namely a missed pair or an \(r\)-set mapping inside \(r\) specified slots. The latter excludes even equality, which the four-map estimate allows. There are only \(2^{O(L)}\) pairs to check. Given partial permutations, the probability that \(a\) unassigned images all land in a prescribed \(z\) of \(w\) remaining positions is \(\binom za/\binom wa\), or zero for an earlier violation. Multiply over independent permutations. Fix each next image without increasing the sum. This is polynomial in \(N\) since \(L=O(\log N)\).

Sample all other balanced maps and permutations, including the outer first branch. In the two representative bounds the number of objects is at least \(N/L\), with block sizes polynomial in \(\log N\). For \(r\le\sqrt N\) the base \(Cq^6(r/W)^5\) is \(N^{-\Omega(1)}\) where \(W\) here counts objects. For larger \(r\) the original bound makes the base at most \(1/2\). Both tails therefore sum to \(N^{-\Omega(1)}\). The first branch has constantly many levels of width \(\Omega(N)\). Its four-map bound with \(q=2\) works the same way, and the matching failures are exponentially unlikely.

In the three row conditions, take \(A\) large enough to give bounds \(H^{-4v}\), \(\exp(-3Dv)\) and \(\exp(-3Dt)\). For \(v\le\sqrt N\) we have \(Q\ge\sqrt N\) and \(H>N/(8Dv)\ge N^{1/3}\) for large \(N\). Thus the first two bounds sum to \(N^{-\Omega(1)}\), and the third sums to at most \(\sum_{t\ge1}D\exp(-3Dt)=N^{-\Omega(1)}\). For larger \(v\) all three decrease at least exponentially in \(v\). A union bound over \(O(\log N)\) scales suffices. These events guarantee all budgets at once.

The powers of two are determined by integer comparisons, for example \(H\le(2d)^{k^2}\) when choosing \(k\) for \(h>D\). We may use \(d=N\) if the requested parameter is larger. Uniform permutations require only polynomially many bounded integer draws. For a strict polynomial time cap use rejection from the next power of two with a sufficiently large multiple of \(\log N\) attempts per draw, counting an abort as failure. No test over all outer terminal sets is used.

\subsection{Depth, work and live values}\label{depth-work-and-live-values}

A row costs \(O(kM+kWD^2+MD)\) wires. There are \(O(D)\) rows, hence \(O(MD^4)\) wires per core, summable to \(O(N)\) over the scales since \(P=D^6\). Use balanced trees except for the incoming merges at hubs with \(h>D\). Within each bank order these merges by bin index, breaking ties by wire. Use the same tie order on each bin\textquotesingle s distribution tree. For \(h>D\) a hub has

\[              F=AD^2 Wk/h\le 2AD^2 kH^{64/k}\]

incoming wires. Thus \(\log F=O(k\log(2d))\) since \(D\le 2\log_2 N\) and \(\log H\le k^2\log(2d)\). Combine consecutive wires in groups of up to \(\lceil(2d)^{1/4}\rceil\) by binary chains, repeatedly grouping the results the same way. Suppress unary merges. This costs \(O(k)\) levels and \(O(kd^{1/4})=O(d)\) depth since \(k=O(1+\sqrt{\log N})\). In wire order one partial value per level suffices. Each path uses just one hub in the cores. All other parts together have depth \(O(\log N)\). In a pebbling, stream even a single such merge in wire order, so the extra space is \(O(k)\) regardless of the length of its chains.

Use the same batches of size \(B\) with \(R=N/B\). Increase the absolute constant in the minimum space bound to ensure \(B\ge L=\max D\). To see all costs, first price \textbf{one} hub. Each of its \(AD^2 Wk/h\) wires costs \(O(PM/W)\) moves. Traverse a bin\textquotesingle s \(M/W\) core inputs separately, each from its shared subtrees in \(O(P)\) moves, including a distribution path of length \(O(\log D)\). This covers bin merges and distribution as well. Hence one hub costs \(O(ND^2k/h)\), also for \(h\le D\) with its ordinary balanced merge. With all core inputs already held, the price drops to \(O(MD^3k/h)\) using \(O(D)\) instead of \(O(P)\) per input. These bounds allow repeated bin computations. A core output requests \(O(D)\) wires per row and each delivery takes \(O(D)\) moves because hub fan-out is \(O(DM/h)\) and \(M/h\le Q\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(P\ge R\) store inputs and outputs as before. From the saved inputs compute every hub individually, retaining the row roots, fewer than \(2M\) hubs altogether. This takes \(O(MD^5)\) moves per core including deliveries, summable to \(O(N)\). The same \(O(B)\) boundary fits.
\item
  For \(P<R\) and \(Q\le\sqrt R\) use direct recomputation. The cost per requested core output is \(O(D^4Q)\) by the one-hub estimate and geometric spacing. As before, summed over these scales this is \(O(R)\).
\item
  There are at most two active scales \(P<R\), \(Q>\sqrt R\). At each, compute \textbf{once for the entire schedule} every hub with \(h\le B\). These sum to at most \(2B\) places and cost \(O(ND^4)=O(NR)\) moves since \(D^6<R\). For \(h>BD^4\) compute each hub on request at cost per core output over these rows of at most \(O(ND^4\sum_{h>BD^4}1/h)=O(N/B)\). All deliveries and output merges add \(O(D^3)=O(R)\) moves per requested port.
\end{enumerate}

Only \(B<h\le BD^4\) remain, at most four rows per active scale. In particular \(h>D\) and \(H<R\). A batch requests \(O(B/D)\) whole output groups, so in one bank it needs at most \(O((B/D)AD/k)=O(B/k)\) distinct hubs. Sweep that bank\textquotesingle s bins in order. Form each bin once from its own inputs, then traverse its distribution tree in the prescribed order, advancing the requested merges. The input sets partition the \(M\) ports within this bank. When bins are the ports themselves, traverse the port distribution tree directly. The sweep takes \(O(N)\) moves including all distributions and erasures. The \(O(k)\) partial values per requested hub use \(O(B)\) places in total. Retain only the requested completed hubs when proceeding to the next bank. Their total over these rows is still \(O(B)\).

The number of sweeps per batch is \(O(1+\sqrt{\log R/\log(2d)})\). Along with the socket paths, local networks and first branch, all other work costs \(O(N)\) per batch plus \(O(NR)\) setup. The retained values and a constant number of nested traversals use \(O(B+\log N)\) places. Choose the batch constant and then \(C\) large enough. Since \(B=\Theta(b)\), summing over batches gives the theorem. Padding to a power of two changes ratios by a constant factor and restriction preserves the schedule.

\textbf{Objection to the explicit construction.} A threshold between recursive levels can be far from either endpoint. Storing only an inner network would still leave the intervening high-load crossings to be recomputed. The separately stored right ports handle exactly these crossings. The space price above includes them. By the converse no logarithmic-depth graph can achieve constant overhead throughout the range. Matching the depth-dependent bound explicitly remains open here.

\section{From routing to predicting outputs}\label{sec:6}

We can now use both halves of the graph theorem. First read the dependencies of a program as a graph. Any small cut would let the program describe too many possible answers with too few symbols. Conversely, weights on the graph give a program. We will separate the tasks of computing a specified function and choosing a function for which both bounds meet.

\subsection{A consequence for straight-line computation}\label{a-consequence-for-straight-line-computation}

Consider an exact straight-line program over an infinite field. Each instruction writes one register using a polynomial of at most two operands, with fixed constants. Inputs may be reread. Emit register values to a write-only stream. Depth measures the longest chain of data dependencies, counting a fresh vertex for each assignment. We charge scalar instructions, with no bit-cost claim.

If every square minor of the \(N\)-by-\(N\) matrix \(A\) is nonzero, computing \(x\mapsto Ax\) in \(b\) registers at depth \(d\) takes

\[ \Omega\left(\frac{N^2}{b}
       \left(1+\sqrt{\frac{\log(N/b)}{\log(2d)}}\right)\right)\]

instructions for \(1\le b\le N\) and \(N>1\). For \(d\ge\log_2(2N)\) the order is achievable at depth \(O(d)\) for \textbf{some} such matrix, the same one for all \(C\log(2N)\le b\le N\). We use the classical circuit correspondence, reviewed in \href{https://eccc.weizmann.ac.il/report/2023/202/download/\#page=15}{Ramya and Shastri, Section 1 and Lemma 20}.

Coalesce all reads of each input into one source, absorb constant-only gates into the instructions, attach one sink per emission and drop unused gates. A cut of \(q\) vertices between \(r\) selected inputs and \(r\) selected outputs would factor the map between them through \(q\) scalars after fixing the other inputs. The chain rule bounds its Jacobian rank by \(q\). This uses polynomial identities, valid since the field is infinite. Thus \(q\ge r\) and the graph is a superconcentrator. A program of \(T\) instructions pebbles it in \(O(T+N)\) moves with \(b+3\) places, allowing two temporary input reads and a result before overwriting. Its depth is at most \(d+1\). For \(N>1\) the distinct dense output forms require at least \(N\) assignments. The lower bound follows, using that observation alone when \(b+3>N/16\).

Conversely, assign indeterminate weights to the edges of the matching graph and take weighted sums at gates. Each minor is a nonzero polynomial, since keeping only the edges of a disjoint routing makes the corresponding submatrix a permutation matrix. Their product is nonzero somewhere over the field. Fix those weights. Replaying the black pebbling gives the program, since every chain of true data dependencies projects to a graph path even under recomputation.

For an explicit lower-bound example take the complex Fourier transform of prime length, by \href{https://arxiv.org/pdf/math/0308286\#page=3}{Chebotarev\textquotesingle s theorem as proved by Tao, Lemma 1.3}. At logarithmic depth and \(b=\lceil\sqrt N\rceil\), the lower bound is \(\Omega(N^{3/2}\sqrt{\log N/\log\log N})\). At power-of-two lengths a single FFT butterfly takes \(O(N^{3/2})\) at those resources by the earlier butterfly decomposition. The matching graph gives no upper bound for the prescribed prime Fourier matrix.

The same lower bound holds at \textbf{all} lengths for polynomial multiplication and cyclic convolution. Fix \(m=\lfloor(N+1)/2\rfloor\) and vary the first \(m\) coefficients of the first factor, setting the others to zero. At output indices \(m-1,\ldots,2m-2\) the matrix is \((y_{m-1+i-j})_{0\le i,j<m}\) in the second factor\textquotesingle s coefficients, with no wrap. In any minor give \(y_u\) weight \(u^2\) and add weights in products. Matching the sorted rows to the sorted columns uniquely minimizes the weight, since uncrossing any inversion strictly decreases it. Thus every minor is a nonzero polynomial. Fix \(y\) making all nonzero and apply the register bound at size \(m\). For \(b>m\) the number of distinct outputs suffices. These applications build on classical connectivity arguments for arithmetic programs, including \href{https://doi.org/10.1016/0022-0000(80)90056-2}{Tompa} and \href{https://doi.org/10.1016/0304-3975(83)90105-6}{Lev and Valiant}. The extra parameter here is the allowed dependency depth.

\textbf{What if there are only two symbols?} The lower bound for both products, charging one step per emission, holds over \textbf{every finite field}, even for arbitrary gates on two field symbols with one symbol as output. It suffices to get the whole answer right on a fraction \(\rho\) of uniform input pairs, where \(\rho>2q^{-B}\), \(q\) is the field size and \(B=b+3\). The program has a fixed sequence of instructions and addresses, including output positions. Independent randomness is allowed if the resource bounds hold for every seed. Fix a seed with at least the average success. In particular the statement applies to success \(2/3\). The finite-alphabet restriction matters because an unrestricted operation on an infinite set can pack a pair into one symbol.

Why can we drop the common specialization of \(y\)? A cut must work for \textbf{every} assignment to the fixed wires. Choose any \(r\) of the first \(m\) input positions and any \(r\) of the indicated output positions. Condition on the second factor \(y\) and on all other first-factor positions. The selected outputs are an affine function of the remaining \(r\) uniform symbols. Its matrix \(A_y\) is the selected Toeplitz minor, even for the cyclic product. The other positions contribute only an offset.

For any nonzero vector \(v\), the equations \(A_yv=0\) impose \(r\) independent linear conditions on \(y\). Indeed the least selected column with a nonzero coefficient gives the largest index of \(y\) in each row, strictly increasing down the rows. Consequently

\[      \mathbb E_y |\ker A_y|=1+(q^r-1)q^{-r}<2 .\]

In particular some specialization is injective for this particular cut. There need not be one for every cut at once.

A cut of \(a\) symbols permits at most \(q^a\) possible answers under the conditioning. Each is correct on at most \(|\ker A_y|\) assignments. Averaging gives \(\rho<2q^{a-r}\). Thus for \(r=4B\) every such cut has more than \(3B\) vertices. Since \(B\ge4\), success \(2/3\) suffices. Keep just the chosen input and output ranges in the dependency graph, treating all other inputs as constants for the purpose of drawing edges. The graph is the same for every specialization. Disjoint paths therefore supply more than \(3B\) routes between any two sets of size \(4B\). At most \(2B\) paths start outside the batch, leaving \textbf{more than} \(B\) inside. This is all the list contradiction needs. The same proof applies with \(m\) in place of \(N\) when \(m\ge16B\). Otherwise use the linear output cost, counting one emission per output if outputs may be copied for free.

\subsection{Predicting bits of integer polynomials}\label{predicting-bits-of-integer-polynomials}

The carry into a product bit can depend on all lower bits. Even for \(x^2\) we cannot randomize a second factor to test a cut. Instead we vary two parts of the common input to two evaluations. One randomizes their difference. The other shifts both answers together, leaving that difference unchanged. This works whenever some second derivative is nonzero.

\textbf{Prediction bound.} Fix an integer polynomial \(f\) of total degree at least two in a fixed number of variables. Give each variable an independent uniform \(N\)-bit value. Ask for \(f\) modulo \(2^N\), one bit per output. For any fixed \(\epsilon>0\), suppose that with probability at least \(2^{-b}\) the program gets at least a \(1/2+\epsilon\) fraction of the bits right. In the preceding fixed-address model with arbitrary binary Boolean gates, \(b\) bits of storage and dependency depth \(d\ge1\), it takes

\[ \Omega_{f,\epsilon}\left(\frac{N^2}{b}
       \left(1+\sqrt{\frac{\log(N/b)}{\log(2d)}}\right)\right)\]

steps for \(1\le b\le N\). The same conclusion holds for the two finite-field products above, replacing \(2^{-b}\) by \(q^{-b}\) and \(1/2\) by \(1/q\), with \(b\) field symbols of storage. Count emissions and fix the random seed as before. Output order is arbitrary but fixed.

\textbf{The cut test.} Take \(r\) input and \(r\) output positions. Fix the other inputs, and let \(p\) be the distribution of the true selected answers under a fresh uniform choice at the \(r\) inputs. Write

\[                  C=\mathbb E\sum_z p(z)^2\]

where the expectation averages over the fixed inputs. Thus \(C\) is the probability of agreement of two true answers when the two evaluations resample just those \(r\) inputs independently. We will find windows of positions where every choice of \(r\) on either side gives \(C\le 4q^{-r}\). For integers put \(q=2\).

At a cut of \(a\) symbols the program can give at most \(q^a\) answers once the other inputs are fixed. Around each answer the number of words agreeing in at least a \(1/q+\epsilon/4\) fraction of positions is at most \(q^{(1-\eta)r}\) for some \(\eta>0\) depending only on \(\epsilon\). Indeed the uniform fraction in this ball is at most \(\exp(-2(\epsilon/4)^2r)\) by the binomial tail bound, and also at most \(2^r q^{-\epsilon r/4}\) by choosing the matching positions. Use the latter for \(q\ge 2^{8/\epsilon}\). By Cauchy-Schwarz on the union of these balls and then averaging, the probability of this accuracy on the selected outputs is at most

\[          \sqrt{q^{a+(1-\eta)r}C}
               \le 2q^{(a-\eta r)/2}.                    \tag{2}\]

Condition on the promised success event. At least an \(\epsilon/2\) fraction of output positions have conditional accuracy at least \(1/q+\epsilon/2\), by averaging. For any \(r\) of these positions the accuracy tested in (2) therefore holds with unconditional probability at least \((\epsilon/4)q^{-b}\). This step needs no independence between mistakes. Take \(r=\lceil A_\epsilon B\rceil\), where \(B=b+3\) and \(A_\epsilon\ge4\) is sufficiently large. Then (2) forces \(a>3B\).

It suffices to find \(\Omega_{f,\epsilon}(N)\) such outputs and as many input positions satisfying the collision bound. We may assume \(b\) is below any sufficiently small constant times \(N\), since otherwise emissions suffice. Use equal numbers of terminals on the two sides, at least \(4r\). Repeat the interval argument with batches of \(r\) targets and tests on \(r\) sources. In (1) the initial number of windows becomes \(O(r/s)=O_\epsilon(B/s)\). More than \(B\) disjoint paths must still start inside the batch. Thus fewer than \(r\) sources can lack a start there, and fewer than \(r\) can share a list. These are the same counting bounds up to constants.

\textbf{Where to test.} Put \(m=\lfloor\epsilon N/64\rfloor\). Number positions from zero. Discard the first \(7m\) and last \(2m\) output positions and partition the rest into consecutive intervals of length \(m\), allowing the last one to be shorter. There are only \(O_\epsilon(1)\) intervals, so some interval starting at \(h\ge7m\) contains \(\Omega_\epsilon(N)\) of the accurate positions above. For either finite-field product take the \(m\) first-factor positions starting at \(\max(0,h+m-N)\). Since \(h\le 2N-2m\), this block fits. All differences of output and input indices lie between \(0\) and \(N-1\). The Toeplitz calculation gives \(C=q^{-r}\mathbb E|\ker A_y|<2q^{-r}\).

\textbf{Two random shifts.} For the integer case choose indices \(i,j\) with \(\partial_j\partial_i f\ne0\), possibly \(i=j\). Let \(\nu\) count factors of two, with \(\nu(0)=\infty\). Except with probability \(2^{-\Omega_f(m)}\) the common low \(m\) bits of each variable ensure

\[       u=\nu(\partial_i f(x))<m,\qquad
       v=\nu(\partial_j\partial_i f(x))<m.              \tag{3}\]

To see this, let \(g\) be the product of these two derivatives and \(e\) its degree. Choose an integer direction \(w\) where its leading homogeneous part has value \(c\ne0\). Adding \(tw\) for uniform \(t\) modulo \(2^m\) preserves the uniform law. For any starting point \(x\), \(g(x+tw)\) has leading coefficient \(c\). Its zeros modulo \(2^m\) occupy at most \(e\) classes modulo \(2^\ell\) for \(\ell=\lceil(m-\nu(c))/e\rceil\), for large \(m\). Otherwise interpolate at \(e+1\) zeros in distinct classes. Each denominator in the leading coefficient formula has valuation at most \(e(\ell-1)<m-\nu(c)\), forcing every summand to have valuation greater than \(\nu(c)\). This proves (3) since failure requires \(2^m\mid g(x)\).

Resample any \(r\) bits of variable \(i\) in \([2m,3m)\). The two inputs coincide with probability \(2^{-r}\). Otherwise write them as \(x\) and \(x+\delta e_i\) with \(s=\nu(\delta)\in[2m,3m)\), where \(e_i\) is a unit vector. Condition on their low \(3m\) bits satisfying (3). Higher bits are uniform and shared. Hence adding the same multiple of \(2^{3m}\) to both copies of a variable, modulo \(2^N\), preserves their joint distribution.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(G(x)=f(x+\delta e_i)-f(x)\). Its coefficients are divisible by \(\delta\), and \(\partial_j G(x)/\delta\) equals \(\partial_j\partial_i f(x)\) modulo \(\delta\). Shift both copies of variable \(j\) by \(2^{3m}T\) for uniform \(T\) modulo \(2^N\). By expansion the change in \(G\) has the form

  \[       2^{3m+s+v}\bigl(aT+2P(T)\bigr),\]

  with \(a\) odd and \(P\) integral. Indeed terms of order two or more are divisible by \(2^{6m+s}\). The expression in parentheses permutes residues modulo every power of two since differences factor as the argument difference times an odd number. As \(3m+s+v\le7m\), the bits of \(G\) in \([h,h+m)\) are uniform even given all its lower bits.
\item
  Now shift both copies of variable \(i\) by \(2^{h-u}U\) for independent uniform \(U\) modulo \(2^N\). This leaves \(G\) unchanged modulo \(2^{h+m}\) since \(h-u+s\ge h+m\). It changes the first answer modulo \(2^{h+m}\) by \(2^h\) times an odd multiple of \(U\), since \(2(h-u)\ge h+m\). Thus the first window is uniform independently of the difference and the lower bits of the first answer.
\end{enumerate}

Let \(X,D\) denote the first answer window and the difference window. These are independent uniform \(m\)-bit words. The second answer window is \(X+D+c\) modulo \(2^m\), where the carry \(c\) can depend on \(D\). For each \(X\) and either choice of \(c\), at most \(2^{m-r}\) values of \(D\) give agreement with \(X\) in the selected positions. Taking both choices costs a factor two. Thus

\[      C\le 2^{-r}+2^{1-r}+2^{-\Omega_f(m)}
        \le 4\cdot 2^{-r}\]

for \(b\) below a sufficiently small constant times \(N\). This proves the bound even when both shifts act on the same variable, as for \(f(x)=x^2\).

\textbf{Why degree matters.} For an affine polynomial the carry from low bits to high takes only constantly many values. Start with the constant term, add the coefficients of the current one bits, emit the parity and halve rounding down. An absolute bound on the carry is the sum of the absolute coefficients including the constant, plus one. Each block acts on the incoming carry by a constant-size function. Compose these functions on a balanced binary tree. Given a block\textquotesingle s incoming carry, evaluating the left child\textquotesingle s function gives the right child\textquotesingle s incoming carry. The left child simply inherits its parent\textquotesingle s carry.

We can therefore compute the exact answer at depth \(O_f(\log(2N))\) using \(O_f(N(1+\log(N/b)))\) steps for \(C_f\log(2N)\le b\le N\). Visit the tree depth first. Above blocks of size \(\Theta_f(b)\) recompute each needed left summary by a fresh balanced traversal. This costs \(O_f(N)\) per level. Within such a block store all summaries and propagate carries once, using a sufficiently small block constant. Suspended traversals and incoming carries need \(O_f(\log N)\) places. Each dependency chain climbs one summary tree and descends through carries, since summaries never depend on incoming carries.

\textbf{Comparison.} \href{https://doi.org/10.1016/0022-0000(91)90014-V}{Abrahamson} studies convolution and integer multiplication on general sequential machines. \href{https://doi.org/10.1016/0304-3975(93)90257-T}{Mansour, Nisan and Tiwari} prove time-space bounds for universal hashing in the branching program model. Our depth factor uses fixed data dependencies and gives no such factor for general branching programs. Compare the random translation in \href{https://arxiv.org/pdf/1504.06804\#page=13}{Thorup, Theorem 3.5} and the contiguous square-bit estimate in \href{https://doi.org/10.1016/j.dam.2006.04.037}{Approximating Boolean functions by OBDDs, Lemma 24}. Here both shifts come from the shared input bits. We need a collision estimate on arbitrary subsets of the window since the program chooses the emission order.

\textbf{A matching finite-field example.} Fix \(\delta>0\). Over any finite field of size \(q\ge N^{1+\delta}\), some linear map attains the prediction bound. For each depth target \(d\ge\log_2(2N)\) one map \(\mathbb F_q^N\to\mathbb F_q^N\) works for all \(C\log_2(2N)\le b\le N\). This is a nonuniform existence result. Use uniform inputs and fixed output addresses. The upper bound computes it exactly at depth \(O(d)\). The lower bound allows arbitrary gates on two symbols and the prediction guarantee above. Constants can depend on \(\delta\) and the advantage \(\epsilon\).

Why can we use such a small alphabet? We used square submatrices to obtain paths from every small set of inputs. But the schedule argument only needs many different lists of reading times. We can let more inputs share each list if the number of lists still has a large logarithm. This allows us to use \textbf{wide rectangles}.

\textbf{How many random choices have to go wrong?} Use the matching graph at depth parameter \(d'=\min(d,N^{\delta/3})\). For large \(N\) this is at least \(\log_2(2N)\). When we shorten the depth this way, the square-root term for \(d'\) is at most \(\sqrt{3/\delta}\), so the time bound changes by at most a constant factor.

Give the edges independent uniform field weights. Each nonsource sums its incoming weighted values. Fix \(w\) inputs and \(w\) outputs. The determinant \(P\) of their transfer matrix is nonzero as a polynomial since we can keep just a disjoint routing. Each edge contributes a rank-one update at most. All paths using it factor into a prefix and a suffix. Thus \(P\) is multilinear. Since each entry has degree at most the depth, \(\deg P\le Cw d'\). Compare \href{https://cs.uwaterloo.ca/~lapchi/papers/matrix-rank.pdf\#page=22}{Cheung, Kwok and Lau, Lemma B.2} for a single rank-preservation test.

Losing \(t\) ranks forces a zero of multiplicity at least \(t\). Expand the determinant in columns about the chosen weights. Any term with fewer than \(t\) changed columns still has dependent unchanged columns. Here multiplicity is the least total degree of a nonzero term after translation.

For a nonzero multilinear polynomial of degree \(D\) at a uniform point the multiplicity is stochastically dominated by a binomial variable with \(D\) trials of probability \(1/q\). This specializes \href{https://arxiv.org/pdf/0912.1436\#page=6}{Geil and Thomsen, Definition 10 and Theorem 11}. Choose a variable in a highest-degree monomial and write \(P=P_0+xP_1\). Fix all other coordinates and let \(m\) be the multiplicity of \(P_1\) there. At \(x=a\), the term \((x-a)P_1\) bounds the multiplicity by \(m+1\). For all but at most one \(a\) the degree-\(m\) part of the translated \(P_0+aP_1\) is nonzero. Thus the conditional probability of multiplicity at least \(t\) is at most

\[    (1-1/q)\mathbf 1_{m\ge t}+q^{-1}\mathbf 1_{m\ge t-1}.\]

Induct on \(D\) using \(\deg P_1=D-1\), starting at a nonzero constant.

\textbf{From squares to rectangles.} Choose \(0<\kappa,\rho<1\) so small that \((1-\rho)(1+2\delta/3)>1+\kappa\). For each \(1\le w\le N\) put \(U=\lceil w(N/w)^{1-\kappa}\rceil\). We want rank at least \(\rho w\) on every choice of \(w\) rows and \(U\) columns. One failure implies at least \(\binom Uw\) deficient squares. With \(t=\lfloor(1-\rho)w\rfloor+1\), divide the expected number of deficient squares by this number. The failure probability is at most

\[ \frac{\binom Nw^2}{\binom Uw}
 \binom{\lfloor Cwd'\rfloor}{t} q^{-t}
 \ \le\
 \left[e^2(N/w)^{1+\kappa}
        (C_\rho d'/q)^{1-\rho}\right]^w.\]

Here \(\binom Uw\ge (U/w)^w\). The bracket is \(O(N^{-\gamma})\) for some \(\gamma>0\), uniformly in \(w\). Summing gives a choice of weights that works simultaneously.

\textbf{Back to the lists.} Use \(r=\lceil AB\rceil\) targets as in the prediction test, where \(B=b+3\) and \(A\) is a sufficiently large constant. Set \(w=\lceil\epsilon r/4\rceil\). Vary \textbf{any \(U\) inputs} independently and fix the rest. Agreement with a fixed answer on any specified \(w\) targets has probability at most \(q^{-\rho w}\) by the rectangle rank. Thus at a cut of size \(a\), \(q^a 2^r q^{-\rho w}\) replaces (2). For large \(N\) this is at most \(q^{a-\rho\epsilon r/8}\). Comparing with \((\epsilon/4)q^{-b}\) forces \(a>3B\) for large enough \(A\).

Thus more than \(B\) disjoint paths must start inside the batch from every \(U\) sources. Fewer than \(U\) sources can miss the batch, and fewer than \(U\) can share any list when \(k\le B\). Here we use the original list length \(k\) with \(B\) in place of \(b\). The interval bound (1) still uses only \(O(B)\) targets. For \(b/N\) small enough, \(U\le N/2\), so the batch costs at least \(N/2\) moves. Counting lists now gives

\[ \kappa\log(N/b)-O(1)\le\log(N/U)
       \le O(k^2\log(2d)).\]

When \(k>B\) the singleton-interval argument still applies to at least \(N/2\) starting sources. This proves the same lower bound. For larger \(b/N\) the output cost suffices. The black schedule computes the map exactly.

This gives no matching upper bound for prescribed products. Demanding half rank at every square size would also exclude fixed fields for an elementary reason. In any three columns of a matrix with more than \(2q^3\) rows, three rows agree. Their three-by-three submatrix has rank at most one.

\Needspace{7\baselineskip}
\section*{Contributions and review}
The author directed the research. OpenAI Codex developed the mathematical arguments and wrote the manuscript. AI systems reviewed the proofs and exposition. Independent human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}